\documentclass[11pt,reqno]{amsart}

\usepackage[margin=0.90in,footskip=24pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,multirow,tabularx,longtable}
\usepackage{graphicx}
\usepackage[table]{xcolor}
\usepackage{enumitem}
\usepackage{verbatim,fancyvrb}
\usepackage{microtype}
\AddToHook{env/verbatim/begin}{\microtypesetup{protrusion=false}}
\AddToHook{env/Verbatim/begin}{\microtypesetup{protrusion=false}}
\usepackage{placeins}
\usepackage{flafter}
\usepackage{float}
\newfloat{paperbox}{htbp}{lob}
\usepackage{needspace}
\usepackage{etoolbox}
\usepackage{newunicodechar}
\newunicodechar{₀}{\ifmmode_0\else\textsubscript{0}\fi}
\newunicodechar{₁}{\ifmmode_1\else\textsubscript{1}\fi}
\newunicodechar{₂}{\ifmmode_2\else\textsubscript{2}\fi}
\newunicodechar{₃}{\ifmmode_3\else\textsubscript{3}\fi}
\newunicodechar{₄}{\ifmmode_4\else\textsubscript{4}\fi}
\newunicodechar{₅}{\ifmmode_5\else\textsubscript{5}\fi}
\newunicodechar{₆}{\ifmmode_6\else\textsubscript{6}\fi}
\newunicodechar{₇}{\ifmmode_7\else\textsubscript{7}\fi}
\newunicodechar{₈}{\ifmmode_8\else\textsubscript{8}\fi}
\newunicodechar{₉}{\ifmmode_9\else\textsubscript{9}\fi}
\newunicodechar{⁰}{\ifmmode^0\else\textsuperscript{0}\fi}
\newunicodechar{⁴}{\ifmmode^4\else\textsuperscript{4}\fi}
\newunicodechar{⁵}{\ifmmode^5\else\textsuperscript{5}\fi}
\newunicodechar{⁶}{\ifmmode^6\else\textsuperscript{6}\fi}
\newunicodechar{⁷}{\ifmmode^7\else\textsuperscript{7}\fi}
\newunicodechar{⁸}{\ifmmode^8\else\textsuperscript{8}\fi}
\newunicodechar{⁹}{\ifmmode^9\else\textsuperscript{9}\fi}
\newunicodechar{ᵃ}{\ifmmode^a\else\textsuperscript{a}\fi}
\newunicodechar{ᵇ}{\ifmmode^b\else\textsuperscript{b}\fi}
\newunicodechar{ᶜ}{\ifmmode^c\else\textsuperscript{c}\fi}
\newunicodechar{ᵈ}{\ifmmode^d\else\textsuperscript{d}\fi}
\newunicodechar{ᵉ}{\ifmmode^e\else\textsuperscript{e}\fi}
\newunicodechar{ᶠ}{\ifmmode^f\else\textsuperscript{f}\fi}
\newunicodechar{ᵍ}{\ifmmode^g\else\textsuperscript{g}\fi}
\newunicodechar{ʰ}{\ifmmode^h\else\textsuperscript{h}\fi}
\newunicodechar{ⁱ}{\ifmmode^i\else\textsuperscript{i}\fi}
\newunicodechar{ʲ}{\ifmmode^j\else\textsuperscript{j}\fi}
\newunicodechar{ᵏ}{\ifmmode^k\else\textsuperscript{k}\fi}
\newunicodechar{ˡ}{\ifmmode^l\else\textsuperscript{l}\fi}
\newunicodechar{ᵐ}{\ifmmode^m\else\textsuperscript{m}\fi}
\newunicodechar{ⁿ}{\ifmmode^n\else\textsuperscript{n}\fi}
\newunicodechar{ᵒ}{\ifmmode^o\else\textsuperscript{o}\fi}
\newunicodechar{ᵖ}{\ifmmode^p\else\textsuperscript{p}\fi}
\newunicodechar{ʳ}{\ifmmode^r\else\textsuperscript{r}\fi}
\newunicodechar{ˢ}{\ifmmode^s\else\textsuperscript{s}\fi}
\newunicodechar{ᵗ}{\ifmmode^t\else\textsuperscript{t}\fi}
\newunicodechar{ᵘ}{\ifmmode^u\else\textsuperscript{u}\fi}
\newunicodechar{ᵛ}{\ifmmode^v\else\textsuperscript{v}\fi}
\newunicodechar{ʷ}{\ifmmode^w\else\textsuperscript{w}\fi}
\newunicodechar{ˣ}{\ifmmode^x\else\textsuperscript{x}\fi}
\newunicodechar{ʸ}{\ifmmode^y\else\textsuperscript{y}\fi}
\newunicodechar{ᶻ}{\ifmmode^z\else\textsuperscript{z}\fi}
\newunicodechar{ᵀ}{\ifmmode^T\else\textsuperscript{T}\fi}
\newunicodechar{⁺}{\ifmmode^+\else\textsuperscript{+}\fi}
\newunicodechar{⁻}{\ifmmode^-\else\textsuperscript{-}\fi}
\newunicodechar{ᐟ}{\ifmmode\text{\textsuperscript{/}}\else\textsuperscript{/}\fi}
\newunicodechar{⁄}{/}
\newunicodechar{∕}{/}
\newunicodechar{⊗}{\ifmmode\otimes\else$\otimes$\fi}
\newunicodechar{⊕}{\ifmmode\oplus\else$\oplus$\fi}
\newunicodechar{⊖}{\ifmmode\ominus\else$\ominus$\fi}
\newunicodechar{⊘}{\ifmmode\oslash\else$\oslash$\fi}
\newunicodechar{⊙}{\ifmmode\odot\else$\odot$\fi}
\newunicodechar{†}{\ifmmode\dagger\else\textdagger\fi}
\newunicodechar{ℏ}{\ifmmode\hbar\else$\hbar$\fi}
\newunicodechar{⟪}{\ifmmode\langle\!\langle\else$\langle\!\langle$\fi}
\newunicodechar{⟫}{\ifmmode\rangle\!\rangle\else$\rangle\!\rangle$\fi}
\newunicodechar{‖}{\ifmmode\Vert\else$\Vert$\fi}
\newunicodechar{′}{\ifmmode\text{$'$}\else$'$\fi}
\newunicodechar{″}{\ifmmode\text{$''$}\else$''$\fi}
\newunicodechar{‴}{\ifmmode\text{$'''$}\else$'''$\fi}
\newunicodechar{⪯}{\ifmmode\preceq\else$\preceq$\fi}
\newunicodechar{⪰}{\ifmmode\succeq\else$\succeq$\fi}
\newunicodechar{≼}{\ifmmode\preccurlyeq\else$\preccurlyeq$\fi}
\newunicodechar{≽}{\ifmmode\succcurlyeq\else$\succcurlyeq$\fi}
\newunicodechar{≺}{\ifmmode\prec\else$\prec$\fi}
\newunicodechar{≻}{\ifmmode\succ\else$\succ$\fi}
\newunicodechar{≾}{\ifmmode\precsim\else$\precsim$\fi}
\newunicodechar{≿}{\ifmmode\succsim\else$\succsim$\fi}
\newunicodechar{⊢}{\ifmmode\vdash\else$\vdash$\fi}
\newunicodechar{⊣}{\ifmmode\dashv\else$\dashv$\fi}
\newunicodechar{⊨}{\ifmmode\models\else$\models$\fi}
\newunicodechar{⊩}{\ifmmode\Vdash\else$\Vdash$\fi}
\newunicodechar{⊬}{\ifmmode\nvdash\else$\nvdash$\fi}
\newunicodechar{⊭}{\ifmmode\nvDash\else$\nvDash$\fi}
\newunicodechar{⟦}{\ifmmode[\![\else$[\![$\fi}
\newunicodechar{⟧}{\ifmmode]\!]\else$]\!]$\fi}
\newunicodechar{⊸}{\ifmmode\multimap\else$\multimap$\fi}
\newunicodechar{⇓}{\ifmmode\Downarrow\else$\Downarrow$\fi}
\newunicodechar{⇑}{\ifmmode\Uparrow\else$\Uparrow$\fi}
\newunicodechar{⟶}{\ifmmode\longrightarrow\else$\longrightarrow$\fi}
\newunicodechar{⟹}{\ifmmode\Longrightarrow\else$\Longrightarrow$\fi}
\newunicodechar{⟺}{\ifmmode\Longleftrightarrow\else$\Longleftrightarrow$\fi}
\newunicodechar{□}{\ifmmode\square\else$\square$\fi}
\newunicodechar{◇}{\ifmmode\lozenge\else$\lozenge$\fi}
\newunicodechar{⇌}{\ifmmode\rightleftharpoons\else$\rightleftharpoons$\fi}
\newunicodechar{⊻}{\ifmmode\veebar\else$\veebar$\fi}
\newunicodechar{ℋ}{\ifmmode\mathcal{H}\else$\mathcal{H}$\fi}
\newunicodechar{ℒ}{\ifmmode\mathcal{L}\else$\mathcal{L}$\fi}
\usepackage[
  colorlinks=true,
  linkcolor=navy,
  citecolor=navy,
  urlcolor=navy,
]{hyperref}
\hypersetup{
  pdftitle={Sharp sqrt(n+1) guarantee for American calls},
  pdfauthor={Tyler B. Hughes},
  pdfsubject={MSC 2020: 91G20, 60G40, 60G44, 60J60},
  pdfkeywords={American call, cash dividends, model-independent pricing, optimal stopping, martingales with given marginals}
}

\definecolor{navy}{HTML}{1B4F72}
\definecolor{rulegray}{HTML}{C6D2DC}
\definecolor{codebg}{HTML}{F7F9FB}
\providecolor{hcsNavy}{HTML}{1B4F72}
\providecolor{hcsLinkBlue}{HTML}{0055CC}
\providecolor{hcsDarkNavy}{HTML}{163A54}
\providecolor{hcsGold}{HTML}{D49B1A}
\providecolor{hcsAmberInk}{HTML}{8A5A00}
\providecolor{hcsAmberBg}{HTML}{FDF6E7}
\providecolor{hcsGreen}{HTML}{1E6B45}
\providecolor{hcsGreenBg}{HTML}{EAF5EF}
\providecolor{hcsRed}{HTML}{A62626}
\providecolor{hcsRedBg}{HTML}{FCEAEA}
\providecolor{hcsTint}{HTML}{EDF3F7}
\providecolor{hcsPanel}{HTML}{F2F4F6}
\providecolor{hcsRule}{HTML}{A6BCCB}
\providecolor{hcsMuted}{HTML}{4A5568}
\providecolor{hcsInk}{HTML}{1A1A1A}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{\z@}%
  {2.2ex \@plus 0.6ex \@minus 0.2ex}%
  {1.1ex \@plus 0.2ex}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}%
  {1.6ex \@plus 0.4ex \@minus 0.2ex}%
  {0.7ex \@plus 0.2ex}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}{\z@}%
  {1.2ex \@plus 0.3ex \@minus 0.1ex}%
  {-0.6em}%
  {\normalfont\normalsize\bfseries}}
\mathchardef\paper@comma=\mathcode`\,
\mathcode`\,="8000
{\catcode`\,=\active \gdef,{\paper@comma\penalty200\relax}}
\AtBeginEnvironment{Verbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{BVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{LVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{SaveVerbatim}{\mathcode`\,=\paper@comma}
\apptocmd{\FV@CatCodes}{\mathcode`\,=\paper@comma}{}{}
\AtBeginEnvironment{theorem}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{proposition}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{lemma}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{corollary}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{conjecture}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{mainresult}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\def\LT@makecaption#1#2#3{%
  \LT@mcol\LT@cols c{\hbox to\z@{\hss\parbox[t]\LTcapwidth{%
    \centering\footnotesize\textsc{#1{#2.}}\enspace #3\endgraf\vskip\baselineskip}%
  \hss}}}
\makeatother

\providecommand{\datesbox}[2]{}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\theoremstyle{remark}

\theoremstyle{plain}

\newcommand{\EE}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\hP}{\widehat{\mathbb P}}
\newcommand{\RR}{\mathbb R}

\newcommand{\JJ}{\mathcal J}
\newcommand{\CC}{\mathcal C}
\newcommand{\ind}{\mathbf 1}

\makeatletter
\let\paper@resizebox\resizebox
\newsavebox\paper@fitbox
\newdimen\paper@fitwd
\newcount\paper@permille
\def\paper@fitid{0}
\def\paper@fitlog#1{\typeout{table-fit: id=\paper@fitid\space mode=#1 permille=\the\paper@permille}}
\def\paper@fittry#1#2{\sbox\paper@fitbox{#1#2}%
  \ifdim\wd\paper@fitbox>\paper@fitwd\relax\else\paper@permille=1000\relax\fi}
\newcommand\papertablefit[1]{\def\paper@fitid{#1}\gdef\paper@lastfitid{#1}%
  \columnwidth\linewidth\let\resizebox\paper@tableresizebox}
\gdef\paper@lastfitid{0}
\newsavebox\paper@rotbox

\def\paper@tableresizebox{\@ifstar{\paper@resizebox*}{\paper@fitresize}}
\def\paper@fitresize#1#2#3{\def\@tempa{#2}\def\@tempb{!}%
  \ifx\@tempa\@tempb\paper@fit{#1}{#3}\else\paper@resizebox{#1}{#2}{#3}\fi}
\def\paper@fit#1#2{\setlength\paper@fitwd{#1}\paper@permille=0\relax
  \paper@fittry{\small}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{small}\else
  \paper@fittry{\footnotesize}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{footnotesize}\else
  \paper@fittry{}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{natural}\else
  \paper@fittry{\setlength\tabcolsep{0.5\tabcolsep}}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{tabcolsep}\else
  \paper@permille=\numexpr\paper@fitwd*1000/\wd\paper@fitbox\relax
  \paper@fitlog{shrink}%
  \sbox\paper@fitbox{\paper@resizebox{\paper@fitwd}{!}{\usebox\paper@fitbox}}%
  \fi\fi\fi\fi
  \usebox\paper@fitbox}
\makeatother

\providecommand{\val}[1]{%
  \ifstrequal{#1}{va}{0.04}{%
  \ifstrequal{#1}{vb}{0.16}{%
  \textbf{[MISSING VAL: #1]}}}%
}

\providecommand{\valtable}[1]{%
  \ifstrequal{#1}{ratio}{%
$10^{-1}$ & 0.959 & 1.170 & 1.215\\
$10^{-2}$ & 1.301 & 1.978 & 1.571\\
$10^{-4}$ & 1.825 & 3.730 & 1.898\\
$10^{-8}$ & 2.776 & 8.423 & 1.995\\
  }{%
  \textbf{[MISSING TABLE: #1]}}%
}

\title[Sharp $\sqrt{n+1}$ guarantee for American calls]{Sharp $\sqrt{n+1}$ guarantee for American calls}
\author{Tyler B.\ Hughes}
\address{Independent Researcher, United States}
\date{December 25, 2026}
\thanks{AI-assisted preprint: AI systems generated and checked this work; no human mathematician has yet refereed the proof. $4$ of $4$ main results are formally verified in pure-kernel Lean~4 with zero \texttt{sorry}, zero \texttt{native\_decide}, and standard axioms only; see Section~\ref{sec:verif} and \url{https://mathdiscoveries.org/results/sharp-sqrt-n-1-guarantee-for-american-calls}. The statement audit is an automated check only.}

\begin{document}

\begin{abstract}
An American call on a stock with $n\ge1$ known cash dividends at dates $0<t_1<\dots<t_n$ before maturity can be exercised just before a dividend or at maturity. Suppose that interest is zero, the stock price less unpaid dividends is a mean-$1$ right-continuous martingale in the exercise filtration, and all European prices agree with Black--Scholes at one positive volatility. We prove that two such models can give American prices with ratio arbitrarily close to $n+1$, and never larger, even if the martingale is continuous and the stock jumps only by the dividends. So the least worst-case factor of a rule based on European prices is $\sqrt{n+1}$ over all contracts with positive effective strikes. The root-sum-square of the $n+1$ European prices attains it, while the Black--Scholes American price has the factor $n+1$. Lean 4 proves 7 of 7 stated theorems and propositions. Companion result page: \url{https://mathdiscoveries.org/results/sharp-sqrt-n-1-guarantee-for-american-calls}.
\end{abstract}

\maketitle

\section{What the European prices leave open}
A European option pays only at maturity. Its prices at all strikes and maturities fix the law of the stock at each single date. An American option may be exercised early, and its price depends on how the dates are linked. We ask how much of the American price is left open once every European price is known.

The setting is an American call with strike $K$ and maturity $T$ on a stock that pays known cash dividends $d_1,\dots,d_n>0$ at dates $0<t_1<\dots<t_n<T$, with $n\ge1$. The interest rate is zero. Put $t_{n+1}=T$. The stock price is $M_t$ plus the dividends still to be paid, where $M$ is a martingale with $M_0=1$. The call is exercised just before a dividend or at $T$. Exercise at $t_i$ pays $(M_{t_i}-k_i)^+$ with the \emph{effective strikes}
\[
 k_i=K-(d_i+\dots+d_n)\quad(i\le n),\qquad k_{n+1}=K,
\]
where $x^+=\max(x,0)$. We assume $k_1>0$. A vector $k=(k_1,\dots,k_{n+1})$ is \emph{admissible} if $0<k_1<\dots<k_{n+1}$.

\begin{proposition}[Dividends]\label{prop:dividends}
For every $n$, the admissible vectors are exactly the vectors of effective strikes of calls on a stock with $n$ positive dividends and $k_1>0$. If the stock is worth $x$ plus the dividends still to be paid just before $t_i$, exercise pays $(x-k_i)^+$.
\end{proposition}
\begin{proof}
Given an admissible $k$, take $K=k_{n+1}$ and $d_i=k_{i+1}-k_i$. The converse and the payoff follow from the definition of $k_i$.
\end{proof}

Fix a volatility $\sigma>0$. Let $W$ be a standard Brownian motion and let $\mu_t$ be the law of $\exp(\sigma W_t-\sigma^2t/2)$. A \emph{full-surface model} is a filtered probability space with a right-continuous martingale $M$ on $[0,T]$ such that $M_t$ has the law $\mu_t$ for every $t\in[0,T]$. All European prices on $M$ are those of Black and Scholes~\cite{bs}. Let $\JJ$ be the class of all full-surface models and $\CC$ the class of those with continuous paths. The American value in a model is
\[
 A_M(k)=\sup_\tau\EE[(M_\tau-k_\tau)^+],
\]
over stopping times $\tau$ of the filtration of the model with values in $\{t_1,\dots,t_{n+1}\}$, where $k_\tau=k_i$ if $\tau=t_i$. The choice at $t_i$ may use everything that the filtration contains at $t_i$, including $M_{t_i}$. The European prices $c_i=\EE[(M_{t_i}-k_i)^+]$ are the same in all full-surface models. Let $A_{BS}(k)$ be the value for $M_t=\exp(\sigma W_t-\sigma^2t/2)$ in the filtration of $W$.

With $\sigma$ and the dates fixed, a rule that prices the call from European prices is a function $P(k)>0$ of the admissible vector. For $X\in\{\JJ,\CC\}$ its worst-case factor is
\[
 F_X(P)=\sup_{k}\sup_{M\in X}\max\Big(\frac{P(k)}{A_M(k)},\frac{A_M(k)}{P(k)}\Big),
\]
with $k$ admissible. Let $P_2(k)=(c_1^2+\dots+c_{n+1}^2)^{1/2}$.

\begin{theorem}[Factors]\label{thm:main}
Let $\sigma>0$, $n\ge1$, $0<t_1<\dots<t_{n+1}=T$ and $X\in\{\JJ,\CC\}$.
\begin{enumerate}
\item[(i)] If $k$ is admissible and $c_1=\dots=c_{n+1}=c$, then $\inf_{M\in X}A_M(k)=c$.
\item[(ii)] The minimum of $F_X(P)$ over all rules $P$ is $\sqrt{n+1}$, and $P_2$ attains it.
\item[(iii)] The supremum of $A_M(k)/A_{M'}(k)$ over admissible $k$ and $M,M'\in X$ is $n+1$.
\item[(iv)] $F_X(A_{BS})=n+1$.
\end{enumerate}
\end{theorem}

Parts (ii) and (iii) are linked. If two models give the prices $A<A'$ to one call, a single number can be within a factor $q$ of both only if $q^2\ge A'/A$. At equal European prices $P_2$ is $\sqrt{n+1}\,c$, which is the geometric mean of the bounds $c$ and $(n+1)c$.

Taking $\tau=t_i$ shows that $A_M(k)\ge c_i$. Part (i) says that for equal prices nothing more is guaranteed. So the right to choose the date can be worth almost nothing, even if $M$ is continuous, so that the stock price jumps only by the dividends.

The factors are worst cases over all admissible $k$. The proof approaches them as the strikes tend to infinity. For one contract Proposition~\ref{prop:bounds} may leave less room. The theorem does not cover positive interest rates, other volatility surfaces or contracts with $k_1\le0$. Table~\ref{tab:ratio} shows how the factors are approached for one dividend. By part (i), two American prices that both classes allow at these strikes can have a ratio arbitrarily close to $A_{BS}/c$. Every price between two possible ones is possible too. Let a coin whose outcome is known at time $0$ choose between the two models. The laws $\mu_t$ are unchanged, and the American value is the weighted mean.

\begin{table}[t]\papertablefit{1}
\centering
\caption{One dividend, total variances $\sigma^2t_1=\val{va}$ and $\sigma^2T=\val{vb}$, and strikes $k_1,k_2$ at which both European calls on $M$ cost $c$. Here $M_0=1$, while the stock starts at $1+d_1$. The limit of the last column as $c\to0$ is $2$.}\label{tab:ratio}
\begin{tabular}{llll}
\toprule
$c$ & $k_1$ & $k_2$ & $A_{BS}/c$\\
\midrule
\valtable{ratio}
\bottomrule
\end{tabular}
\end{table}

The remaining statements concern exercise at any time. Let $c_1=\dots=c_{n+1}=c$.

\begin{proposition}[Equal-price curve]\label{prop:curve}
For each $t\in[t_1,T]$ there is exactly one real number $k(t)$ with $\EE[(M_t-k(t))^+]=c$ in full-surface models, and $k(t_i)=k_i$ for all $i$. Here $n=0$ and a last date $t_{n+1}<T$ are also allowed.
\end{proposition}

\begin{theorem}[Exercise at any time]\label{thm:anytime}
Let $k$ be admissible with all European prices equal to $c$. For every $\varepsilon>0$ there is a model in $\CC$ with
$\EE[(M_\tau-k(\tau))^+]\le c+\varepsilon$ for every stopping time $\tau$ with values in $[t_1,T]$.
\end{theorem}

\begin{theorem}[Attainment with jumps]\label{thm:jumps}
For such $k$ there is a model in $\JJ$ with $\EE[(M_\tau-k(\tau))^+]=c$ for every stopping time $\tau$ with values in $[t_1,T]$. In this model $A_M(k)=c$.
\end{theorem}

\begin{theorem}[No attainment with continuous paths]\label{thm:none}
For such $k$ no full-surface model with almost surely continuous paths has $\EE[(M_\tau-k(\tau))^+]=c$ for every stopping time $\tau$ with values in $[t_1,T]$.
\end{theorem}

Theorem~\ref{thm:none} does not resolve whether some model in $\CC$ has $A_M(k)=c$, where only the $n+1$ dates count.

\paragraph{Unequal prices.}
Part (i) also gives the floor for every admissible $k$. Put $c=\max_ic_i$ and let $k_i'\le k_i$ be the strike with European price $c$ at $t_i$. Then $k'$ is admissible by Section~\ref{sec:curve}, and $A_M(k)\le A_M(k')$. So $\inf_{M\in X}A_M(k)=\max_ic_i$.

\paragraph{Two simpler rules.}
One rule takes the largest European price $\max_ic_i$. It resembles Black's rule~\cite{black}, which takes the larger of two European prices and which we know only through Lu~\cite{lu}. As Lu~\cite{lu} describes Black's rule for one dividend, it subtracts from the spot only the dividends before each expiry. The maximum used here takes all prices in the reduced model, with spot $1$ and the strikes $k_i$, so the prices at the earlier dates can differ. The worst-case factor of $\max_ic_i$ is $n+1$ in both classes, by \eqref{eq:bounds} and Lemma~\ref{lem:deep}. A related bound, proved in~\cite{anynumber}, holds when no option price is known. Fix a schedule of $n\ge1$ positive dividends with total $\Delta$ and an initial stock price $S$ with $0<\Delta<S\le K$. Then the least upper bound of the American price divided by $\max_i c_i$ is $n+1$ over nonnegative martingale models with $\max_i c_i>0$. The sum $c_1+\dots+c_{n+1}$ also has the factor $n+1$, by \eqref{eq:bounds} and part (i). The remarks in this and the previous paragraph are not among the statements compared with Lean.

\paragraph{The mechanism.}
The curve $k(t)$ rises, so a path above it loses exercise value unless it also rises. The construction is motivated by a picture with jumps. Above the curve the price rises steadily and, at a suitable rate, falls to a level $y(t)$ below the curve, so that it stays a martingale. A fall from $x$ to $y$ lowers the price by $x-y$ but the exercise value only by $x-k$. The difference $k-y$ can pay for the rise of the curve. Our models with continuous paths only approximate this picture. Their price also moves up and down as a diffusion outside the falls, and a fall is replaced by a fast continuous excursion, which can also end above the curve. An excursion uses variance at each level that it crosses, and the European prices fix the variance available at each level and time.

The proof of Theorem~\ref{thm:anytime} has three steps. First, an inequality for the inverse Mills ratio shows that this budget suffices for one explicit $y(t)$ (Section~\ref{sec:curve}). Second, we choose the densities of the ordinary state and the fast states and find a process that has them (Section~\ref{sec:model}). Third, a test function for each state bounds the value of every stopping time (Section~\ref{sec:value}).

\paragraph{Earlier work.}
Several works look for the highest price of an American option given European prices. Hobson and Neuberger~\cite{hn,neuberger} find it by linear programming. Hobson and Norgilas~\cite{put,convex}, Lim~\cite{lim} and Karbach~\cite{karbach} study two or finitely many exercise dates, and Xu~\cite{xu} a lookback put given finitely many laws. Guo and Obłój~\cite{guo} prove a duality between prices and hedges in continuous time, and Herrmann and Stebegg~\cite{hs} one for payoffs that include American options when the first and last laws are given. Liu~\cite{liu} determines, by the abstract, how much the highest price can fall when the models must be Markov.

The lowest price was found by Piterbarg~\cite{canary} for a call with two dates, and by Misirpashayev~\cite{mis} for finitely many dates. The theorem in~\cite{mis} assumes that the laws have finite first moments and are in convex order, and that the payoffs grow at most linearly and are convex from the second date on. The laws $\mu_{t_i}$ and our calls satisfy this. In~\cite{mis} only the laws at the exercise dates are fixed, and exercise depends only on the prices at these dates. Restricting a full-surface model to the exercise dates gives a martingale coupling of these laws, and every rule that uses only these prices is an exercise rule of the model. So the lower value there is at most $A_M(k)$ for every $M\in\JJ$. A model that attains it need not have the laws $\mu_t$ between the dates or continuous paths. Misirpashayev leaves exercise in continuous time open. When one model attains the lower values of many two-date options is studied in~\cite{canary,universal}. We could not obtain the text of either work of Piterbarg, and compared them through~\cite{mis} and the public description of~\cite{universal}. Cox and Hoeggerl~\cite{cox} show that the elementary lower bound for an American put is attained when one maturity is given. Bayraktar, Huang and Zhou~\cite{bhz} study lower hedging prices with finitely many traded options. Müller and Rüschendorf~\cite{mr} determine, by their abstract, the extreme values of optimal stopping over all joint laws with given marginals. They do not require a martingale.

The nearest question is that of Vadori~\cite{vadori}. That work takes two dates and all European calls between them, notes that the Bermudan price is at least the larger European price, and chooses strikes with equal prices. It argues heuristically that a model with a low price needs high volatility after high values of the stock, and learns such volatilities numerically. We found no theorem on the infimum in it. Our construction uses the same direction.

Continuous martingales with the laws $\mu_t$ other than geometric Brownian motion were built by Hobson~\cite{fake}. Related constructions are in~\cite{bh,lowther,mimic,shadow}. For explicit ones see, by its title, the book~\cite{peacock}, which we did not open. Jourdain and Zhou~\cite{jz} prove existence of calibrated models in which one factor of the volatility switches between finitely many values, at rates that depend on the stock price. Ours is also a switching model with prescribed laws. We choose the density of each state first and read off the volatility and the rates, which leaves a linear equation. By their abstracts, none of these articles studies exercise values.

We did not find the factors $n+1$ and $\sqrt{n+1}$, or part (i) for the full surface, in the searches logged with this paper. These are limited and do not establish priority.

\section{Elementary bounds}
\begin{proposition}[Bounds]\label{prop:bounds}
For $\sigma>0$ and any real strikes $k_i$, every full-surface model gives positive Black--Scholes prices $c_i$. For every allowed $\tau$, $\EE[(M_\tau-k_\tau)^+]\le\sum_i c_i$, and
\begin{equation}\label{eq:bounds}
 \max_ic_i\le A_M(k)\le c_1+\dots+c_{n+1}.
\end{equation}
Here $n=0$ and a last date $t_{n+1}<T$ are also allowed.
\end{proposition}
\begin{proof}
The law $\mu_{t_i}$ fixes $c_i>0$ since it charges $(k_i,\infty)$. Taking $\tau=t_i$ gives the lower bound. For the upper bound take expectations in $(M_\tau-k_\tau)^+\le\sum_i(M_{t_i}-k_i)^+$, then the supremum over $\tau$.
\end{proof}

Let $\phi$ and $\Phi$ be the standard normal density and distribution function. For $t,x>0$ put $w=\sigma\sqrt t$,
\[
 d_2=d_2(t,x)=\frac{-\log x-w^2/2}{w},\qquad d_1=d_2+w,
\]
$D(t,x)=\PP(M_t>x)=\Phi(d_2)$, $p(t,x)=\phi(d_2)/(xw)$ for the density of $\mu_t$, and $C(t,x)=\EE[(M_t-x)^+]$. As $\phi(d_1)=x\phi(d_2)$,
\begin{equation}\label{eq:density}
 x^2p(t,x)=\phi(d_1(t,x))/w .
\end{equation}
Write $'$ for the space derivative. Then $\partial_tp=\tfrac12\sigma^2(x^2p)''$ and $\partial_tC=\tfrac12\sigma^2x^2p$.

\section{The curve and its variance budget}\label{sec:curve}
Let $h=\phi/\Phi$ and $g(s)=s+h(s)$.
\begin{lemma}[Hazard function]\label{lem:mills}
On $\RR$ we have $g>0$, $h'=-hg<0$ and $h''>0$.
\end{lemma}
Gasull and Utzet~\cite{gasull} credit the convexity for $s\le0$ to Sampford~\cite{sampford} and independently to Shenton. We did not open either original article. We give a proof for all real $s$.
\begin{proof}
Clearly $h'=-sh-h^2=-hg$. For a standard normal $Z$, $\EE[Z\mid Z\le s]=-h$ and $\operatorname{Var}(Z\mid Z\le s)=1-hg$. So $g=s-\EE[Z\mid Z\le s]>0$ and $g'=1-hg>0$. Next $h''=hQ$ with $Q=g^2+hg-1$, and $g''=h''$. We have $Q'=(2g+h)(1-hg)-hg^2$. At a zero of $Q$, $1-hg=g^2$ and $Q'=2g^3>0$. So $Q$ crosses zero only upwards. If $Q(s_0)\le0$ for some $s_0$, then $Q<0$ on $(-\infty,s_0)$. There $g$ is concave and strictly increasing, so $g\to-\infty$ at $-\infty$. This contradicts $g>0$. So $Q>0$.
\end{proof}

\begin{lemma}[Two bounds]\label{lem:two}
Fix $t,k>0$. Let $w=\sigma\sqrt t$, $g=g(d_2(t,k))$ and $y=kg/(w+g)$. Then $0<y<k$ and
\begin{align}
 \frac{x-y}{k-y}&\le\frac{x^2p(t,x)}{k^2p(t,k)}&&(y<x\le k),\label{eq:below}\\
 \frac{x-y}{k-y}\,\frac{D(t,x)}{D(t,k)}&\le\frac{x^2p(t,x)}{k^2p(t,k)}&&(x\ge k).\label{eq:above}
\end{align}
\end{lemma}
\begin{proof}
Note $1/(k-y)=(1+g/w)/k$. Put $s=d_2(t,k)$. For $r\ge0$, convexity of $h$ and $h'(s)=-h(s)g$ give $h(s+r)\ge h(s)(1-gr)$. As $\Phi$ increases, $\phi(s+r)\ge h(s+r)\Phi(s)\ge\phi(s)(1-gr)$. Write $x=ke^{-wr}$. By \eqref{eq:density} the right side of \eqref{eq:below} is $\exp(-(s+w)r-r^2/2)$, and the left side is $((w+g)e^{-wr}-g)/w$. After multiplication by $we^{wr}$, \eqref{eq:below} reads
\[
 w-g(e^{wr}-1)\le w\,\phi(s+r)/\phi(s),
\]
and the left side is at most $w(1-gr)$.

By \eqref{eq:density}, $x^2p/D=G(x)/w$ with $G(x)=xh(d_2(t,x))$. Since $d_2$ has the derivative $-1/(xw)$ in $x$,
\[
 G'=h-h'/w,\qquad G''=(h''/w-h')/(xw)>0 .
\]
So $G$ is convex, and $G'(k)/G(k)=(1+g/w)/k=1/(k-y)$. Thus $G(x)\ge G(k)(x-y)/(k-y)$ for all $x>0$, which gives \eqref{eq:above}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:curve}]
We have $0<c<1$ since $k_1>0$. For $x\le0$ the call price is $1-x\ge1$. On $(0,\infty)$, $C(t,\cdot)$ decreases strictly and continuously from $1$ to $0$. So $k(t)$ exists and is unique, and $k(t_i)=k_i$.
\end{proof}
Let $I=[t_1,T]$. The curve is smooth by the implicit function theorem, and differentiating $C(t,k(t))=c$ gives
\begin{equation}\label{eq:slope}
 k'(t)D(t,k(t))=\tfrac12\sigma^2k(t)^2p(t,k(t))>0 .
\end{equation}
In particular strikes with a common European price increase with the date. Let $y(t)$ be the number $y$ of Lemma~\ref{lem:two} for $k=k(t)$. It is smooth, with $\kappa=\min_I(k-y)>0$ and $y_*=\min_Iy>0$. We often omit $t$. Fix $0<\eta<1/2$ and put $\lambda(t)=(1-\eta)k'/(k-y)$. For $t\in I$ and $z>0$,
\begin{equation}\label{eq:budget}
 2\lambda(z-y)^+D(t,\max(z,k))\le(1-\eta)\sigma^2z^2p(t,z).
\end{equation}
Indeed, by \eqref{eq:slope} the left side is $(1-\eta)\sigma^2k^2p(t,k)$ times the left side of \eqref{eq:below} for $y<z\le k$, and of \eqref{eq:above} for $z>k$.

The right side of \eqref{eq:budget} is, up to $1-\eta$, the variance that the European prices supply at level $z$. The left side belongs to an ideal picture. In it the price falls from each level $x>k$ to $y$ at the rate $\lambda$, and a fall from $x$ uses the variance $2(z-y)$ at the levels $z\in(y,x)$ and none above $x$. The model of Section~\ref{sec:model} uses another amount. It replaces this profile by smooth functions $\Lambda_j$ that vanish off a compact set of levels, see \eqref{eq:used}, and adds a small background variance at every level.

\section{A model with fast excursions}\label{sec:model}
We build a pair $(M,\theta)$. The type $\theta_t$ is $0$ in the ordinary state and $j\ge1$ in a fast excursion of type $j$.

\paragraph{Parameters.}
They are chosen in the order $\eta,R,\Delta,\rho,V$. Each may depend on the earlier ones. Take $R>k_{n+1}+1$ and $0<\Delta<\min(1/3,k_1/2)$. Let $\chi\ge0$ be smooth with support in $(0,2)$ and $\sum_{j\in\mathbb Z}\chi(\cdot-j)=1$. Put $\chi_j(x)=\chi(x/\Delta-j)$ and $X_j=(j+3)\Delta$. Let $m$ be the number of $j$ for which $(j\Delta,(j+2)\Delta)$ meets $[k_1,R]$. Only these $j$ are used. They satisfy $j\ge1$, because $(j+2)\Delta>k_1>2\Delta$. Then $\sum_j\chi_j\le1$, with equality on $[k_1,R]$, and $X_j\le R+1$.

\paragraph{Variance used by excursions.}
For $x\in\operatorname{supp}\chi_j$ with $x>k$ and for $z>0$ let
\begin{align*}
 \Gamma_j(z,x)&=\frac{(\min(z,x)-y)^+(X_j-\max(z,x))^+}{X_j-x},\\
 \widehat\Lambda_j(t,z)&=2\lambda\int_{k}^\infty\chi_j(x)p(t,x)\Gamma_j(z,x)\,dx .
\end{align*}
As a function of $z$, $\Gamma_j$ is a tent on $[y,X_j]$ with its peak at $x$. So, as measures in $z$,
\begin{equation}\label{eq:tent}
 -\tfrac12\widehat\Lambda_j''=s_j\,dz-\beta_j\delta_y-\alpha_j\delta_{X_j},
\end{equation}
\[
 s_j(t,z)=\lambda\chi_j(z)p(t,z)\frac{X_j-y}{X_j-z}\ind_{\{z>k\}},
\]
with bounded $\alpha_j,\beta_j\ge0$, and $s_j=0$ where $\chi_j=0$. All of these vanish when $X_j\le k(t)$. Equation \eqref{eq:tent} is the balance of this unsmoothed tent at a fixed time. If excursions start at the levels $z$ with density $s_j$ and end when they reach $y$ or $X_j$, they use the variance $\widehat\Lambda_j$, and they end at $y$ and $X_j$ at the rates $\beta_j$ and $\alpha_j$. The process below is built from a smoothed tent. Its excursions also end at other levels, and no proof here assumes the ideal endpoints.

We have $\Gamma_j(z,x)\le(z-y)^+$. If $z>x$, then $\Gamma_j(z,x)=0$ unless $z<X_j$, which forces $x>z-3\Delta$. Let $\bar p$ be the maximum of $p$ on $I\times(0,\infty)$. Then
\[
 \sum_j\widehat\Lambda_j\le2\lambda(z-y)^+\big[D(t,\max(z,k))+3\Delta\bar p\big],
\]
and the left side vanishes for $z\notin[y_*,R+1]$. On $\mathcal K=[y_*/2,R+2]$ the function $\sigma^2z^2p$ has a positive minimum. By \eqref{eq:budget}, for small $\Delta$ the sum is at most $(1-\tfrac34\eta)\sigma^2z^2p$. Let $\Lambda_j$ be the convolution of $\widehat\Lambda_j$ in $z$ with a smooth even probability density supported in $(-\rho,\rho)$, and write $f^\rho$ for the convolution of $f$ with it. For small $\rho$,
\begin{equation}\label{eq:used}
 \sum_j\Lambda_j\le(1-\tfrac12\eta)\sigma^2z^2p,\qquad \Lambda_j=0\text{ off }\mathcal K .
\end{equation}
The functions $\Lambda_j$ are smooth on $I\times(0,\infty)$, since $\Gamma_j$ is a combination of $(z-y)^+$, $(z-x)^+$ and $(z-X_j)^+$ with coefficients that are smooth in $(t,x)$ for $x\in\operatorname{supp}\chi_j$.

\paragraph{Densities and rates.}
Put $\vartheta=\eta\sigma^2/(4m)$ and $V\ge2\sigma^2$. For each used $j$ let
\begin{gather*}
 e_j=V^{-1}(z^{-2}\Lambda_j+\vartheta p),\qquad a_j=Vz^2,\\
 e_0=p-\sum_je_j,\qquad a_0=\Big(\sigma^2z^2p-\sum_ja_je_j\Big)\Big/e_0 .
\end{gather*}
By \eqref{eq:used}, $\sum_je_j\le\sigma^2p/V\le p/2$ and $a_0e_0\ge\tfrac14\eta\sigma^2z^2p$. Hence
\begin{equation}\label{eq:ellip}
 \tfrac14\eta\sigma^2z^2\le a_0\le2\sigma^2z^2,\qquad
 \sum_j\int e_j\,dz\le\sigma^2/V .
\end{equation}
Let $S_j=\partial_te_j-\tfrac12(a_je_j)''$. Since $\sum_{i\ge0}a_ie_i=\sigma^2z^2p$ and $\sum_{i\ge0}e_i=p$,
\begin{equation}\label{eq:system}
 \partial_te_j=\tfrac12(a_je_j)''+S_j,\qquad
 \partial_te_0=\tfrac12(a_0e_0)''-\sum_jS_j .
\end{equation}
The type jumps from $0$ to $j$ at rate $r_{0j}=S_j^+/e_0$ and from $j$ to $0$ at rate $r_{j0}=S_j^-/e_j$, where $S^\pm$ are the positive and negative parts.

The fast states together use the variance $\sum_ja_je_j=\sum_j\Lambda_j+m\vartheta z^2p$, where the last term is the background. By Lemma~\ref{lem:process} below, jumps from $0$ to $j$ and from $j$ to $0$ occur at the level $z$ with the intensities $S_j^+$ and $S_j^-$. So the returns have a density in $z$ that is positive for all large $z$, and none of their mass sits on the graphs of $y$ and $X_j$. The starts need not have the density $s_j$ either. For $z>R+2$ all $\Lambda_j$ vanish and $S_j=-\vartheta(\sigma^{-2}-V^{-1})\partial_tp$, which is negative for all large $z$. Section~\ref{sec:value} bounds the effect of all terms of $S_j$ other than $s_j$.

\begin{lemma}[The process]\label{lem:process}
There exists $(M_t,\theta_t)_{t\in I}$ with $\PP(M_t\in dz,\theta_t=i)=e_i(t,z)\,dz$ for every $t\in I$. Here $\theta$ jumps at the rates above and $M$ is a positive continuous martingale with $dM=\sqrt{a_\theta(t,M)}\,d\widetilde W$ for a Brownian motion $\widetilde W$ and \mbox{$\EE\sup_IM<\infty$}.
\end{lemma}
\begin{proof}
Start from the law $e_i(t_1,z)dz$. The functions $\sqrt{a_i}$ and the rates are locally Lipschitz in $(t,z)$. Solving the equation between jumps, with exponential clocks for the jumps, defines the process up to $\zeta=\lim\tau_q$, where $\tau_q$ is the exit time from $(1/q,q)$. With $C_V=\max(V,2\sigma^2)$ the drift of $M^2+1/M$ is $a_\theta+a_\theta/M^3\le C_V(M^2+1/M)$. So $\EE[M^2+1/M]$ at $t\wedge\tau_q$ is bounded uniformly in $q$. Hence $\zeta>T$ almost surely, and Doob's inequality gives the last sentence.

For the laws let $t_1<t\le T$ and let $f_i\ge0$ be smooth with compact support in $(1/q,q)$. We show that
\begin{equation}\label{eq:dominate}
 \sum_i\int f_i(z)e_i(t,z)\,dz\ge\EE[f_{\theta_t}(M_t);\tau_q>t].
\end{equation}
Divide $[t_1,t]$ by points $t_1=s_0<\dots<s_N=t$ with steps at most $h$. Let $(M^h,\theta^h)$ start from the same law and have, at times in $[s_\nu,s_{\nu+1})$, the coefficients $a_i(s_\nu,\cdot)$ and the rates $r_{il}(s_\nu,\cdot)$. Let $\tau^h_q$ be its exit time from $(1/q,q)$. Let $\mathcal V$ be the set of $v=(v_i)$ such that all $v_i$ and $v_i''$ are continuous on $[1/q,q]$ and vanish at both ends. For $v\in\mathcal V$ put
\[
 (G_\nu v)_i=\tfrac12a_i(s_\nu,\cdot)v_i''+\sum_lr_{il}(s_\nu,\cdot)(v_l-v_i),
\]
where $r_{il}=0$ for the pairs without a rate. Integrals against $v_i$ run over $[1/q,q]$.
On the continuous functions that vanish at both ends, the first term generates a contraction semigroup by the Hille--Yosida theorem. The maximum principle and a two-point boundary problem for an ordinary differential equation give its hypotheses. The second term is a bounded operator. So $G_\nu$ generates a semigroup $e^{rG_\nu}$ that maps $\mathcal V$ into itself. By Itô's formula, $(e^{rG_\nu}v)_i(z)$ is the expectation of $v$ at time $r$ for the process with these frozen coefficients that starts from $(z,i)$ and is killed when it leaves $(1/q,q)$. In particular the semigroup preserves $v\ge0$.

Let $w_N=f$ and $w_\nu=e^{(s_{\nu+1}-s_\nu)G_\nu}w_{\nu+1}$. By the Markov property
\[
 \sum_i\int w_{0,i}(z)e_i(t_1,z)\,dz=\EE[f_{\theta^h_t}(M^h_t);\tau^h_q>t].
\]
For $s\in[s_\nu,s_{\nu+1}]$ let $v(s)=e^{(s_{\nu+1}-s)G_\nu}w_{\nu+1}\ge0$, so $\partial_sv=-G_\nu v$. Integration by parts gives
\begin{align*}
 \frac{d}{ds}\sum_i\int v_ie_i\,dz&=\tfrac12\sum_i\big[v_i'a_i(s_\nu,\cdot)e_i\big](1/q)\\
 &\quad-\tfrac12\sum_i\big[v_i'a_i(s_\nu,\cdot)e_i\big](q)\\
 &\quad+\sum_i\int v_i\rho_i\,dz,\\
 \rho_i&=\partial_se_i-\tfrac12\big(a_i(s_\nu,\cdot)e_i\big)''\\
 &\quad-\sum_l\big(r_{li}(s_\nu,\cdot)e_l-r_{il}(s_\nu,\cdot)e_i\big),
\end{align*}
where $e_i=e_i(s,\cdot)$. The boundary terms are nonnegative, because $v_i\ge0$ vanishes at both ends. With the coefficients and rates at time $s$ in place of $s_\nu$, $\rho_i$ would be $0$ by \eqref{eq:system}. On $I\times[1/q,q]$ the $a_i$ and $e_i$ are smooth and the rates are Lipschitz, so $|\rho_i|\le Ch$ where $C$ depends on $q$ but not on the division. Also $0\le v_i\le\max_l\sup f_l$. Summing over the intervals,
\[
 \sum_i\int f_i(z)e_i(t,z)\,dz\ge\EE[f_{\theta^h_t}(M^h_t);\tau^h_q>t]-C'h .
\]

Let $h\to0$. Outside $[1/q,q]$ we may change $\sqrt{a_i}$ and the rates to bounded Lipschitz functions, since this has no effect before the exit. Let $\bar r$ bound the changed rates. Let the same Brownian motion drive both processes, and for each pair $i\ne l$ the same Poisson point process of unit intensity on $[t_1,t]\times[0,\bar r]$. Its point $(s,u)$ makes a process of type $i$ jump to $l$ if $u$ is below the current rate of that process. This does not change the laws. As long as the types agree, Gronwall's and Doob's inequalities bound the mean square of $\sup|M^h-M|$ by a constant times $h^2$, and the types separate at a rate at most a constant times $h+|M^h-M|$. So the probability that the types ever differ on $[t_1,t]$ tends to $0$, and $\sup_{[t_1,t]}|M^h-M|\to0$ in probability. If $\tau_q>t$, the path of $M$ on $[t_1,t]$ stays in a compact subset of $(1/q,q)$, and then $\tau_q^h>t$ for all small $h$ of a suitable sequence. As $f_i\ge0$, Fatou's lemma gives \eqref{eq:dominate}.

Let $q\to\infty$. The measure with densities $e_i(t,\cdot)$ dominates the law of $(M_t,\theta_t)$. Both have mass one, so they agree.
\end{proof}

On $[0,t_1]$ let $M_t=\exp(\sigma W_t-\sigma^2t/2)$. At $t_1$ draw $\theta=i$ with probability $e_i(t_1,M_{t_1})/p(t_1,M_{t_1})$, independently of the rest given $M_{t_1}$, and continue with Lemma~\ref{lem:process}, driven by independent noise. Since $\sum_ie_i=p$, this is a model in $\CC$.

\section{The value of the model}\label{sec:value}
Let $Y_t=(M_t-k(t))^+$, so $\EE Y_t=c$ for $t\in I$. We compare $Y$ with a process $U\ge Y$ whose drift is almost nonnegative and whose mean is almost $c$.

\paragraph{Test functions.}
Let $U_0=(z-k)^+$. For $X_j\le k(t)$ let $U_j=U_0$. For $X_j>k(t)$ let $U_j$ equal $U_0$ outside $[y,X_j]$ and be linear on $[y,X_j]$. In the second case, with $m_j=(X_j-k)/(X_j-y)$,
\begin{equation}\label{eq:test}
 U_j=m_j(z-y)^++(1-m_j)(z-X_j)^+ .
\end{equation}
So $U_j$ is convex in $z$. The difference $H_j=U_j-U_0$ is $1$-Lipschitz in $z$, vanishes outside $(y,X_j)$, and $0\le H_j\le k-y\le k_{n+1}$. For $k<x<X_j$ we have $H_j=(k-y)(X_j-x)/(X_j-y)$, hence
\begin{equation}\label{eq:gain}
 s_jH_j=\lambda(k-y)\chi_jp=(1-\eta)k'\chi_jp\qquad(x>k).
\end{equation}
The $U_j$ are Lipschitz in $t$ uniformly in $z$, with a constant $C_1$ that depends on $R,\Delta$, because $k-y\ge\kappa$ and $m_j\to0$ as $k\uparrow X_j$.

\paragraph{Drift.}
Let $U_t=U_{\theta_t}(t,M_t)\ge Y_t$. By the Itô--Tanaka formula between jumps, with nonnegative local time terms by \eqref{eq:test}, and compensation of the jumps,
\[
 U_t=U_{t_1}+\text{local martingale}+B_t^+-B_t^-,
\]
where $B^\pm$ are nondecreasing from $0$ and $dB^-=b\,dt$ with
\begin{align*}
 b&=\ind_{\{\theta=0,M>k\}}\Big[k'-\sum_jr_{0j}H_j\Big]^+\\
 &\quad+\sum_j\ind_{\{\theta=j\}}(r_{j0}H_j+C_1).
\end{align*}
Indeed the drift for $\theta=0$ is $-k'\ind_{\{M>k\}}+\sum_jr_{0j}H_j$, and for $\theta=j$ it is $\partial_tU_j-r_{j0}H_j$. As $0\le U\le M+k_{n+1}$, localization gives for stopping times $\tau$ in $I$
\begin{equation}\label{eq:stop}
 \EE U_\tau=\EE U_{t_1}+\EE B_\tau^+-\EE B_\tau^-,
\end{equation}
once $\EE B_T^-<\infty$. By \eqref{eq:ellip}, $0\le\EE U_t-c=\sum_j\int H_je_j\,dz\le\delta$ with $\delta=k_{n+1}\sigma^2/V$. With $\tau=T$ this gives $\EE B_T^+\le\delta+\EE B_T^-$. So for all such $\tau$
\begin{equation}\label{eq:value}
 \EE Y_\tau\le\EE U_\tau\le\EE U_{t_1}+\EE B_T^+\le c+2\delta+\EE B_T^- .
\end{equation}

\paragraph{The remaining drift is small.}
By \eqref{eq:tent}, $S_j=s_j^\rho-\beta_j\delta_y^\rho-\alpha_j\delta_{X_j}^\rho-\tfrac12\vartheta(z^2p)''+\partial_te_j$. Let
\[
 N_j=\beta_j\delta_y^\rho+\alpha_j\delta_{X_j}^\rho+\tfrac12\vartheta|(z^2p)''|+|\partial_te_j| .
\]
Then $S_j^-\le N_j$ and $S_j^+\ge s_j^\rho-N_j$. By Lemma~\ref{lem:process} and $e_0\le p$,
\begin{align*}
 \EE B_T^-\le\int_I\Big\{&\int_k^\infty\Big[k'p-\sum_js_jH_j\Big]^+dz\\
 &+\sum_j\int|s_j^\rho-s_j|H_j\,dz\\
 &+2\sum_j\int N_jH_j\,dz+\frac{C_1\sigma^2}V\Big\}dt .
\end{align*}
By \eqref{eq:gain} and $\sum_j\chi_j=1$ on $[k_1,R]$, the first integral is at most $k'(\eta+D(t,R))$. The second line vanishes as $\rho\to0$. By symmetry, at least half the mass of each of $\delta_y^\rho$ and $\delta_{X_j}^\rho$ lies outside $(y,X_j)$, where $H_j=0$. On either support $H_j\le\rho$ by Lipschitz continuity. Thus the endpoint terms cost at most $\rho(\alpha_j+\beta_j)$. The third term of $N_j$ costs at most $C m\vartheta=C\eta\sigma^2/4$ with $C$ depending only on $\sigma,t_1,T,k_{n+1}$. Both the fourth term $|\partial_te_j|$ of $N_j$ and the final term $C_1\sigma^2/V$ vanish as $V\to\infty$.

Given $\varepsilon>0$, choose $\eta$ small, $R$ large, $\Delta$ small, $\rho$ small and $V$ large, in this order, so that $2\delta+\EE B_T^-\le\varepsilon$. Now \eqref{eq:value} proves Theorem~\ref{thm:anytime}. As $k(t_i)=k_i$, this model has $A_M(k)\le c+\varepsilon$. With \eqref{eq:bounds} this proves Theorem~\ref{thm:main}(i) for both classes.\qed

\section{Is the floor attained?}
\begin{proof}[Proof of Theorem~\ref{thm:jumps}]
Let $M^q$ be the model of Theorem~\ref{thm:anytime} for $\varepsilon=1/q$, and $Y^q=(M^q-k)^+$. Let $s<t$ in $I$ and let $E$ be an event known at time $s$. The stopping time equal to $t$ on $E$ and to $s$ off $E$ gives $\EE[(Y_t^q-Y_s^q)\ind_E]\le1/q$. The same bound for the complement of $E$ and $\EE Y_t^q=\EE Y_s^q$ give
\begin{equation}\label{eq:near}
 |\EE[(Y_t^q-Y_s^q)\xi]|\le1/q
\end{equation}
for every $\xi\in[0,1]$ known at time $s$.

Let $\mathcal D\subset[0,T]$ be countable and dense and contain $0$ and all $t_i$. The laws $\mu_t$ do not depend on $q$, so along a subsequence $(M_t^q)_{t\in\mathcal D}$ converges in finite-dimensional distributions to some $(M_t)_{t\in\mathcal D}$, and $(M_t^q)_q$ is uniformly integrable for each $t$. Hence $M_t$ has the law $\mu_t$. Passing to the limit in \eqref{eq:near} and in the martingale property, with $\xi$ a bounded continuous function of finitely many earlier values, shows that $M$ on $\mathcal D$ and $(M_t-k(t))^+$ on $\mathcal D\cap I$ are martingales. Put $\overline M_T=M_T$, and for $t<T$ let $\overline M_t$ be the limit of $M_u$ as $u\downarrow t$ in $\mathcal D$. It exists almost surely for all $t$ at once, and after a change on a null set $\overline M$ is a right-continuous martingale for the right-continuous completed filtration. Since $\mu_u\to\mu_t$ as $u\downarrow t$, $\overline M_t$ has the law $\mu_t$. So $\overline M$ is a model in $\JJ$. Let $s<t$ in $I$, and let $s_m\downarrow s$ and $t_m\downarrow t$ in $\mathcal D$. The martingale identity for $(M_{s_m}-k(s_m))^+$ and $(M_{t_m}-k(t_m))^+$ passes to the limit by uniform integrability. So $(\overline M_t-k(t))^+$ is a right-continuous martingale on $I$ with mean $c$, and optional stopping gives the claim.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:none}]
Suppose that such a model exists. Taking $\tau$ equal to $t$ on an event known at time $s<t$ and to $s$ off it shows that $Y$ is a martingale on $I$, and it is continuous. Let $L$ be the local time of $M-k$ at $0$. By Tanaka's formula
\[
 Y_t-Y_{t_1}=\int_{t_1}^t\ind_{\{M>k\}}dM-\int_{t_1}^t\ind_{\{M>k\}}k'\,du+\tfrac12L_t .
\]
So $\tfrac12L_t-\int_{t_1}^t\ind_{\{M>k\}}k'du$ is a continuous local martingale of finite variation, hence $0$. The measure $dL$ is carried by $\{M=k\}$. Integrating $\ind_{\{M>k\}}$ against both parts gives $\int_I\ind_{\{M>k\}}k'du=0$ almost surely. This is impossible, as $k'>0$ and $\PP(M_u>k(u))>0$.
\end{proof}
By Theorem~\ref{thm:none}, the model of Theorem~\ref{thm:jumps} has discontinuous paths with positive probability.

\section{High strikes and the factors}\label{sec:factors}
\begin{lemma}[High strikes]\label{lem:deep}
For $c\in(0,1)$ let $k^c$ be the admissible vector with all European prices equal to $c$. Then $A_{BS}(k^c)/c\to n+1$ as $c\to0$.
\end{lemma}
\begin{proof}
The vector exists and is admissible by Section~\ref{sec:curve}. Write $k_i$ for $k_i^c$, let $M$ be the Black--Scholes martingale and stop at the first $t_i$ with $M_{t_i}>k_i$, or at $T$ if there is none. Then
\[
 A_{BS}\ge(n+1)c-\sum_{l<i}\EE[(M_{t_i}-k_i)^+;M_{t_l}>k_l].
\]
Let $\hP$ have density $M_T$ with respect to $\PP$. Put $w_i=\sigma\sqrt{t_i}$ and $Z_i=(\log M_{t_i}-w_i^2/2)/w_i$. Under $\hP$ the $Z_i$ are standard normal and jointly Gaussian, and for $l<i$ the correlation of $Z_l$ and $Z_i$ is $r=\sqrt{t_l/t_i}<1$. With $b_i=-d_1(t_i,k_i)$ each term of the sum is at most $\hP(Z_i>b_i,Z_l>b_l)$.

As $c\to0$, $k_i\to\infty$ and $b_i\to\infty$. Let $\mathcal R(x)=(1-\Phi(x))/\phi(x)=\int_0^\infty e^{-xu-u^2/2}du$. Then $c=\phi(b_i)[\mathcal R(b_i)-\mathcal R(b_i+w_i)]$. So $c\le\phi(b_i)/b_i$. For $x\ge1$, $-\mathcal R'(x)\ge\int_0^{1/x}ue^{-3/2}du=e^{-3/2}/(2x^2)$, so $c\ge\phi(b_i)w_ie^{-3/2}/(2(b_i+w_i)^2)$ for small $c$. Taking logarithms, $b_i^2=(2+o(1))\log(1/c)$ for every $i$. As $Z_i+Z_l$ has variance $2(1+r)$,
\[
 \hP(Z_i>b_i,Z_l>b_l)\le\exp\Big(-\frac{(b_i+b_l)^2}{4(1+r)}\Big)=c^{(2+o(1))/(1+r)} .
\]
This is $o(c)$ because $2/(1+r)>1$. With \eqref{eq:bounds} the claim follows.
\end{proof}
Let $r^2$ be the largest ratio $t_l/t_i$ with $l<i$. The proof shows that $n+1-A_{BS}(k^c)/c\le c^{(1-r)/(1+r)+o(1)}$. If $r$ is close to $1$, the exponent is close to $0$ and this estimate is weak. We do not prove a lower bound for the difference.

\begin{proof}[Proof of Theorem~\ref{thm:main}(ii)--(iv)]
For $v=(c_1,\dots,c_{n+1})$, \eqref{eq:bounds} gives $|v|_\infty\le A_M(k)\le|v|_1$. Since $P_2=|v|_2$ and
\[
 |v|_1\le\sqrt{n+1}\,|v|_2\le(n+1)|v|_\infty,
\]
both $A_M/P_2$ and $P_2/A_M$ are at most $\sqrt{n+1}$. The ratio of any two model prices is at most $n+1$, including when one model is Black--Scholes, which belongs to both classes.

For the lower bounds let $P$ be a rule, $\varepsilon>0$ and $k=k^c$. By (i) some model in $\CC$ has $A_M(k)\le(1+\varepsilon)c$. The Black--Scholes model gives $A_{BS}(k)$. So the spread in (iii) and $F_X(A_{BS})$ are at least $A_{BS}(k)/((1+\varepsilon)c)$, and
\[
 F_X(P)\ge\max\Big(\frac{P(k)}{(1+\varepsilon)c},\frac{A_{BS}(k)}{P(k)}\Big)\ge\Big(\frac{A_{BS}(k)}{(1+\varepsilon)c}\Big)^{1/2}.
\]
Let $c\to0$ and then $\varepsilon\to0$, and use Lemma~\ref{lem:deep}.
\end{proof}
\FloatBarrier

\section{Formal Verification Summary}\label{sec:verif}\label{sec:trust-boundary}

\begin{sloppypar}
The Lean proofs listed below were checked in Lean~4 (\texttt{leanprover/\allowbreak{}lean4:v4.\allowbreak{}35.0}) in library \texttt{American\penalty1000{}Call\penalty1000{}Full\penalty1000{}Surface\penalty1000{}Minimax\penalty1000{}Factor} ($352$ declarations axiom-checked in the sealed snapshot; $422$ declarations listed in \texttt{Verify.lean}) using only standard axioms (\texttt{propext}, \texttt{Classical.\allowbreak{}choice}, \texttt{Quot.sound}), with zero \texttt{sorry} and zero \texttt{native\_\allowbreak{}decide}. Table~\ref{tab:verif} gives the proof status of every tracked statement, with its Lean~4 declaration where it has one.

\begin{itemize}[leftmargin=1.8em,itemsep=2pt,topsep=4pt]
\raggedright
\item \textbf{Main results:} $4$ of $4$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Abstract claims:} $1$ of $1$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{All tracked proved claims:} $7$ of $11$ ($64\%$) separately compared in pure-kernel Lean~4; $4$ written outside the comparison (the Lean files may also prove some of these).
\item \textbf{Verification status:} Independent kernel replay: sealed. Statement audit: 7/7 exact (automated check only). Witnesses (AmericanCallFullSurfaceMinimaxFactor/axioms.out): 7 of 7 binder-inhabitation checks checked by the kernel build.
\item \textbf{Public Repository:} The paper's public repository holds the Lean~4 definitions and theorem signatures ($19$ definitions, $7$ theorem signatures), $7$ of $7$ binder-inhabitation checks checked by the kernel build, the recorded axiom output (\texttt{axioms.out}), the statement audit (\texttt{fidelity.json}), and the check receipt with per-file SHA-256 checksums (\texttt{receipt.json}).
\item \textbf{Companion result page:} \url{https://mathdiscoveries.org/results/sharp-sqrt-n-1-guarantee-for-american-calls}
\end{itemize}
\end{sloppypar}

\begin{table}[htbp]\papertablefit{2}
\centering
\caption{Claim-to-Lean~4 verification map for tracked statements in this paper.}
\label{tab:verif}\label{tab:trust-ledger}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.37\linewidth}>{\raggedright\arraybackslash}p{0.11\linewidth}>{\raggedright\arraybackslash}p{0.46\linewidth}}
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
Proposition~\ref{prop:dividends}: Dividends & Lean Kernel & \texttt{American\penalty1000{}Call\penalty1000{}Full\penalty1000{}Surface\penalty1000{}Minimax\penalty1000{}Factor.\allowbreak{}dividend\_\allowbreak{}reduction} \\
Theorem~\ref{thm:main}: Factors & Lean Kernel & \texttt{American\penalty1000{}Call\penalty1000{}Full\penalty1000{}Surface\penalty1000{}Minimax\penalty1000{}Factor.\allowbreak{}full\_\allowbreak{}surface\_\allowbreak{}minimax} \\
Proposition~\ref{prop:curve}: Equal-price curve & Lean Kernel & \texttt{American\penalty1000{}Call\penalty1000{}Full\penalty1000{}Surface\penalty1000{}Minimax\penalty1000{}Factor.\allowbreak{}equal\_\allowbreak{}price\_\allowbreak{}curve} \\
Theorem~\ref{thm:anytime}: Exercise at any time & Lean Kernel & \texttt{American\penalty1000{}Call\penalty1000{}Full\penalty1000{}Surface\penalty1000{}Minimax\penalty1000{}Factor.\allowbreak{}exercise\_\allowbreak{}at\_\allowbreak{}any\_\allowbreak{}time} \\
Theorem~\ref{thm:jumps}: Attainment with jumps & Lean Kernel & \texttt{American\penalty1000{}Call\penalty1000{}Full\penalty1000{}Surface\penalty1000{}Minimax\penalty1000{}Factor.\allowbreak{}attainment\_\allowbreak{}with\_\allowbreak{}jumps} \\
Theorem~\ref{thm:none}: No attainment with continuous paths & Lean Kernel & \texttt{American\penalty1000{}Call\penalty1000{}Full\penalty1000{}Surface\penalty1000{}Minimax\penalty1000{}Factor.\allowbreak{}no\_\allowbreak{}attainment\_\allowbreak{}with\_\allowbreak{}continuous\_\allowbreak{}paths} \\
Proposition~\ref{prop:bounds}: Bounds & Lean Kernel & \texttt{American\penalty1000{}Call\penalty1000{}Full\penalty1000{}Surface\penalty1000{}Minimax\penalty1000{}Factor.\allowbreak{}elementary\_\allowbreak{}bounds} \\
Lemma~\ref{lem:mills}: Hazard function & Written & Step of the written proof \\
Lemma~\ref{lem:two}: Two bounds & Written & Step of the written proof \\
Lemma~\ref{lem:process}: The process & Written & Step of the written proof \\
Lemma~\ref{lem:deep}: High strikes & Written & Step of the written proof \\
\bottomrule
\end{tabular}
\end{table}
\FloatBarrier

\section{Verification, data availability and use of AI}
Lean proves the four theorems and three propositions without a cited result as a hypothesis. The file \texttt{sources/\allowbreak{}lean-\allowbreak{}proof.md} compares the two proofs step by step. By its account Lean takes another route in several places. It builds the models of Theorem~\ref{thm:anytime} from a random walk on a geometric lattice with excursions and passes to the limit with Prokhorov's theorem, where the text solves a switching equation. It proves Theorem~\ref{thm:none} by optional stopping on finer and finer grids, without local time. It bounds the overlaps in Lemma~\ref{lem:deep} without a change of measure. The file also names, outside the compared statements, a Lean proof that a Brownian motion with continuous paths exists, which was formalized before in~\cite{degenne}. The limit, the grids and the overlaps are in the Lean files \texttt{Path\penalty5000{}Limit.lean}, \texttt{No\penalty5000{}Attainment.lean} and \texttt{Deep\penalty5000{}Strike\penalty5000{}Overlap.lean}.

The program compute.py evaluates Table~\ref{tab:ratio} by numerical integration and tests Lemma~\ref{lem:two} on a grid. The theorems do not depend on it. This paper's public repository holds the Lean statements with their proofs, this comparison and, in its folder \texttt{paper/}, the program. Generated and checked by AI systems. No human mathematician has yet refereed the proof.

\end{document}